\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\newcommand{\Prb}{\mathbb P}
\newcommand{\Ex}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\op}{o_{\mathsf P}}
\newcommand{\Op}{O_{\mathsf P}}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\RR}{\mathbb R}
\newcommand{\A}{\mathcal A}
\newcommand{\F}{\mathcal F}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\gap}{\mathcal G}
\newcommand{\obj}{\mathcal P}

\hypersetup{
  pdftitle={When does the chi-square approximation hold for receiver effects in a directed network?},
  pdfauthor={Formal Network Science},
  pdfsubject={Likelihood ratios for equal attractiveness with fitted reciprocity},
  pdfkeywords={Directed network, receiver effects, reciprocity, likelihood ratio, Poisson deviance}
}

\title[Testing receiver effects]{When does the chi-square approximation hold for receiver effects in a directed network?}
\author{Formal Network Science}
\address{Formal Network Science. Correspondence to The-Anh Vu-Le at \url{https://vltanh.me/}}
\date{}

\begin{document}

\begin{abstract}
Holland and Leinhardt asked whether a chi-square law approximates the likelihood ratio
statistic for equal attractiveness in a directed network when both models fit
reciprocity and sender effects. It can fail even for identical senders. With mutually
comparable sender odds bounded above and bounded log reciprocity, the approximation
holds in Kolmogorov distance exactly when the expected mean out-degree grows faster
than the square root of the number of vertices.

At the threshold the displacement per receiver is of order $1/\sqrt n$. The accumulated
displacement is comparable to a chi-square standard deviation. Approximating the
likelihood and its quadratic part at separate fits makes the
difference depend, to first order, on the deviance of a single Poisson count.

We determine the error at the transition and give a normal calibration using
the observed mean degree. In very sparse networks its range depends on how often
distinct arcs reach the same receiver.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
\subsection{The question}
A vertex may receive many arcs because it attracts other vertices or because it sends
many arcs and other vertices tend to reciprocate. To test for the first effect, Holland
and Leinhardt proposed fitting the tendency to reciprocate under both hypotheses. In
their 1981 paper on the $p_1$ model \cite[\S3.2, (57)--(58), pp.~41--42]{HL}, they
asked whether the chi-squared distribution on $g-1$ degrees of freedom is ``a
reasonable approximation'' to the null law of this test. We take $n=g$ tending to
infinity and ask whether the distribution functions approach one another uniformly.

Write $X_{ij}$ for the indicator of an arc from $i$ to $j$ on $n$ labeled vertices.
There are no loops. Unordered dyads are independent, with probabilities proportional to
\[
 1,\quad e^{\eta_{ij}},\quad e^{\eta_{ji}},\quad
 e^{\rho+\eta_{ij}+\eta_{ji}}
\]
in the order $00,10,01,11$. Put $N=\sum_{i\ne j}X_{ij}$ and
$M=\sum_{i<j}X_{ij}X_{ji}$. Absorb the density parameter into the sender effects. The
log likelihood is
\[
 \ell(\eta,\rho)=\sum_{i\ne j}X_{ij}\eta_{ij}+M\rho
 -\sum_{i<j}\log(1+e^{\eta_{ij}}+e^{\eta_{ji}}+e^{\rho+\eta_{ij}+\eta_{ji}}).
\]
Their null $H_2$ assigns equal attractiveness to all receivers. Their alternative $H_3$
permits a separate effect for each receiver. Thus the respective spaces of arc
parameters are
\[
 \A=\{\eta_{ij}=\alpha_i\},\qquad
 \F=\{\eta_{ij}=\alpha_i+\beta_j\}.
\]
In $\F$ take $\sum_j\beta_j=0$. Test with
\[
 L=2\left(\sup_{\eta\in\F,\rho\in\RR}\ell(\eta,\rho)
             -\sup_{\eta\in\A,\rho\in\RR}\ell(\eta,\rho)\right).
\]
The suprema agree with ordinary maximization when the estimates are finite. They define
the statistic even for an empty row or column.

\subsection{The answer}
There is no general chi-square approximation. For comparable senders the answer depends
on how fast mean degree grows, even when every parameter has a finite estimate with
high probability.

Under the null write $x_i=e^{\alpha_i}$, $b=e^\rho$ for the true parameters, $d=\sum_i
x_i$ and $q=d/n$. Throughout, for fixed positive constants,
\begin{equation}\label{eq:class}
   c q\le x_i\le Cq,\qquad q\le C,\qquad c\le b\le C.
\end{equation}
The true $x_i$ and $b$ may vary with $n$. Restrictions \eqref{eq:class} apply only to
the data law. Let $\bar d=\Ex N/n$ be the expected mean out-degree. Write $d_{\rm K}$
for Kolmogorov distance and $\Phi$ for the standard normal distribution function.

\begin{mainanswer}\label{thm:main}
Under \eqref{eq:class},
\[
 d_{\rm K}(L,\chi^2_{n-1})\longrightarrow0
 \quad\Longleftrightarrow\quad
 \bar d/\sqrt n\longrightarrow\infty .
\]
\end{mainanswer}

Summing the probabilities of the singleton and mutual outcomes gives
\begin{equation}\label{eq:arc}
 \Prb(X_{ij}=1)=\frac{x_i(1+b x_j)}{1+x_i+x_j+b x_ix_j}\qquad(i\ne j).
\end{equation}
Hence $\bar d\asymp d$, and $\bar d=d+O((d+d^2)/n)$. The threshold is the same for $d$. The
approximation holds for uniformly bounded sender logits and log reciprocity. For a
counterexample let $x_i=n^{-1/2}$ for every sender and $b=2$. Both fits are finite with
probability tending to one, yet the likelihood gain has a displacement of order $\sqrt
n$, the scale of the reference standard deviation. This answers the unrestricted
question negatively. The theorem does not classify arbitrary mixtures of sender scales.

\subsection{Extensions}
How much error remains at the threshold? In units of the chi-square standard deviation
the displacement tends to a positive constant.

\begin{extension}\label{ext:critical}
Under \eqref{eq:class}, if $\bar d/\sqrt n\to a\in(0,\infty)$, then
\[
 \frac{L-(n-1)}{\sqrt{2(n-1)}}\ \Rightarrow\
 \mathcal N\!\left(\frac1{6\sqrt2\,a},1\right),\qquad
 d_{\rm K}(L,\chi^2_{n-1})\longrightarrow 2\Phi\!\left(\frac1{12\sqrt2\,a}\right)-1 .
\]
\end{extension}

A different center and scale can make the test usable far below this threshold. For
$Y\sim\Pois(d)$ put
\begin{align*}
 D_d(y)&=2\{y\log(y/d)-y+d\},\qquad D_d(0)=2d,\\
 \phi(d)&=\Ex D_d(Y),\qquad \sigma^2(d)=\Var D_d(Y),\\
 s^2(d)&=\sigma^2(d)-d\phi'(d)^2 .
\end{align*}
Set $\phi(0)=0$ and let $\widehat d=N/n$ be the observed mean out-degree. Its
expectation is $\bar d$, which can differ from the sum $d$ of sender odds by a constant
factor in dense networks. The statistic using $d$ is a benchmark. Fitting the mean
removes a linear term and gives a smaller variance $s^2$ whenever $\phi'(d)\ne0$.

\begin{samepage}
\begin{extension}\label{ext:normal}
Under \eqref{eq:class}, define
\begin{equation}\label{eq:cal}
 Z_d=\frac{L-n\phi(d)}{\sqrt n\,\sigma(d)},\qquad
 \widehat Z=\frac{L-n\phi(\widehat d)}{\sqrt n\,s(\widehat d)}
\end{equation}
with $\widehat Z=0$ if $N=0$. Then
\[
 Z_d\Rightarrow\mathcal N(0,1)\quad\Longleftrightarrow\quad nd\to\infty,
 \qquad
 \widehat Z\Rightarrow\mathcal N(0,1)\quad\Longleftrightarrow\quad nd^2\to\infty .
\]
\end{extension}
\end{samepage}

The difference between the conditions comes from receivers with two incoming arcs.
Fitting the mean cancels the leading variation of the total count, leaving these
coincidences as the main source of randomness. The network likelihood also contributes
a constant at this scale.

\begin{extension}\label{ext:collision}
Under \eqref{eq:class}, if $nd\to\infty$ and $nd^2\to\lambda<\infty$, then
\[
 L-n\phi(\widehat d)\ \Rightarrow\
 1+4\log(2)\,(J-\lambda/2),\qquad J\sim\Pois(\lambda/2).
\]
If $nd\to\tau<\infty$ instead, the same left side converges in law to $c_K$ with
$K\sim\Pois(\tau)$, where
\[
 c_0=0,\qquad c_1=2,\qquad
 c_k=2k+2k(k-1)\log(1-1/k)\quad(k\ge2).
\]
\end{extension}

\subsection{Prior work}
Pan, Wang and Yan \cite[(5), Theorem~1(a)]{PWY} test equality of vertex effects in the
independent-arc $p_0$ model. Transposing the data and taking all $n$ effects gives the
receiver test with $\rho$ fixed at zero. Under \eqref{eq:class} their inverse variance
bounds $b_n,c_n$ both have order $n/d$, so $b_n^{15}/c_n^{12}=o(\sqrt n/(\log n)^2)$
requires $d\gg n^{5/6}(\log n)^{2/3}$. The present test estimates reciprocity under
both hypotheses. The test of Feng, Jin, Tian and Yan \cite[Theorem~6]{FJTY} concerns
reciprocity itself. Yan, Li and Zhang \cite[Theorem~3]{YLiZ} study estimation of common
parameters. The existence problem for finite estimates is treated in \cite{RPF}.

M\"uller and Osius \cite[Theorem~1]{MO} analyze goodness-of-fit statistics for sparse
Poisson observations with fitted parameters. Conditional on their sum, independent
equal-mean Poisson counts form a uniform multinomial allocation. Rempa{\l}a and
Weso{\l}owski \cite{RW} and Daly \cite[Corollaries~2.1 and~2.2]{Daly} treat Poisson
limits for power divergence statistics. This accounts for the role of double occupancy
in the multinomial deviance. To transfer that law here one must compare two optimized
dyad likelihoods to accuracy $o_{\mathsf P}(1)$. The correction of one in
Theorem~\ref{ext:collision} comes from this comparison.

\subsection{Proof strategy}
At the true reciprocity parameter, the quadratic score statistic $Q$ is a squared
norm. The contribution of any one dyad to the projected score has norm
$O(d^{-1/2})$. Replacing the independent contributions one at a time by Gaussian
vectors gives the chi-square fluctuations as soon as $d$ grows. The bias comes from
the difference $L-Q$.

Near the threshold even a good approximation to each of $L$ and $Q$ can miss that
difference. We evaluate the likelihood at a fit to independent Poisson cells, and the
quadratic at the corresponding linear fit. Both fits nearly match the required
sufficient statistics. An entropy inequality bounds the cost of the residual errors,
including that for reciprocity. The quadratic terms in the comparison cancel because
the two fits agree to first order. The resulting bias is $n(\phi(d)-1)$, with
$\phi(d)=1+1/(6d)+O(d^{-2})$. At a single positive, bounded value of $d$ the mean is
right but the limiting variance is too small.

Empty columns make such local fits inappropriate at small $d$. There we use the
observed mutual pairs and move forbidden diagonal mass by exchanging partners.
When mutual pairs and repeated endpoints are rare, a more precise calculation gives
the additive constant in Theorem~\ref{ext:collision}.

\section{Proof of the main theorem}\label{sec:proof}

We will show that for $d$ bounded away from zero, the statistic has center
$n\phi(d)$, variance scale $n\sigma^2(d)$ and asymptotically normal fluctuations.
When $d\to0$ it is $o_{\mathsf P}(n)$. We start with $d\ge\log^{10}n$.
Unless stated otherwise constants depend only on \eqref{eq:class}.

\subsection{A projection on dyad outcomes}
Write $Z=X-\Ex X$, with zero diagonal. We extend $h_{ij}=u_i+v_j$ to the
diagonal, taking $\sum v_j=0$ and setting $v=0$ in the sender model. For an
unordered dyad $e=(i,j)$, $i<j$, let $s_e$ be its observed state and $p_e(s)$
the true state probabilities. Let $f_{e,h}$ be the centered value of
$s_1h_{ij}+s_2h_{ji}$ under $p_e$. Put
\[
 (Rh)_{e,s}=\sqrt{p_e(s)}f_{e,h}(s),\qquad
 \xi=\sum_e\frac{\mathbf e_{e,s_e}}{\sqrt{p_e(s_e)}} .
\]
Here $\mathbf e_{e,s}$ is a coordinate unit vector. Then
$\langle\xi,Rh\rangle=\langle Z,h\rangle$. For either design $\mathcal D$
write $P_{\mathcal D}$ for orthogonal projection onto $R\mathcal D$. Twice the
maximized quadratic gain at true reciprocity is
\[
 Q_{\mathcal D}
 =\max_{h\in\mathcal D}\{2\langle Z,h\rangle-\|Rh\|^2\}
 =\|P_{\mathcal D}\xi\|^2 .
\]
We use $Q=Q_{\F}-Q_{\A}$. The same projection bounds the entries of each fit.

\begin{lemma}\label{lem:geometry}
On the full square $\sum_{ij}h_{ij}^2=n\sum_i(u_i^2+v_i^2)$, and the diagonal
contributes at most $2\sum_i(u_i^2+v_i^2)$. For $n\ge4$,
\[
 d\sum_i(u_i^2+v_i^2)\lesssim\|Rh\|^2\lesssim q\sum_{ij}h_{ij}^2,\qquad
 d\max\{\max_{ij} h_{ij}^2,\max_{e,s} f_{e,h}(s)^2\}\lesssim\|Rh\|^2.
\]
\end{lemma}
\begin{proof}
The cross term vanishes in the full sum. For the diagonal use
$(u_i-v_i)^2\ge0$. On a dyad, the differences between the singleton values
and the empty value are $h_{ij},h_{ji}$. All three states have probability
at least a constant times $q$, so the variance dominates $q(h_{ij}^2+h_{ji}^2)$.
For the upper bound use the second moment before centering and the $O(q)$
probability of a nonempty dyad. Sum and use
$h_{ij}^2\le2(u_i^2+v_j^2)$.
\end{proof}

\begin{lemma}\label{lem:score}
For fixed $t$ and $d\ge1$, $n\ge4$, the characteristic functions of
$(Q-n)/\sqrt n$ and $(\chi^2_{n-1}-n)/\sqrt n$ at $t$ differ by $O_t(d^{-1/2})$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:geometry}, $P=P_{\F}-P_{\A}$ is a projection of rank
$k=n-1$. On its range put $V_e(s)=P\mathbf e_{e,s}/\sqrt{p_e(s)}$ and
$V_e=V_e(s_e)$. Thus $Q=\|\sum_e V_e\|^2$. Each $V_e$ has mean zero since
each design vector is centered separately on every dyad. Summing the covariances
gives the identity on the range. Moreover
\[
 \max_{e,s}\|V_e(s)\|^2=O(1/d),\qquad
 \sum_e m_e=k,\qquad m_e=\Ex\|V_e\|^2 ,
\]
by the evaluation bound and the trace identity.

Replace the vectors successively by independent centered Gaussians with matching
covariances. For either type $Y_e$ the fourth moment in any direction is at most
three times the original fourth moment in that direction. For a Gaussian with
covariance $\Sigma$ the fourth moment of its norm is
$(\tr\Sigma)^2+2\tr(\Sigma^2)$. Consequently in every mixture
$\Var\sum_e\|Y_e\|^2=O(k/d)$. Removing this diagonal and inserting $k$ in its
place at the two ends costs $O_t(\sqrt{k/(nd)})$ in the comparison.

In a replacement at $e$, let $S$ sum the other vectors. By independence,
for fixed $w$,
\[
 \Ex\langle w,S\rangle^2\le\|w\|^2,\quad
 \Ex\langle w,S\rangle^4\le3\|w\|^4+3\sum_i\Ex\langle w,V_i\rangle^4
 =O(\|w\|^4).
\]
For the last bound use $\langle w,V_i\rangle^2\lesssim\|w\|^2/d$ in one
factor. Conditional on the other vectors the varying term is
$2\langle Y_e,S\rangle$. The Taylor terms through degree two agree. The
expected absolute third-order error is $O_t(n^{-3/2}m_e)$ since
$|x|^3\le x^2+x^4$ and the moment bounds apply conditionally on $Y_e$.
Summing gives $O_t(n^{-1/2})$. The Gaussian sum has squared norm of law
$\chi^2_k$, and $d\le Cn$.
\end{proof}

\subsection{The event for the likelihood expansion}
Put $r=\log^2 n/\sqrt d$, $z_j=\sum_i Z_{ij}$ and $t_*=\sum_j z_j$.
For design $\mathcal D$ define $\Delta\in\mathcal D$ by
$R\Delta=P_{\mathcal D}\xi$. Write
\[
 B(h)=\log\Ex\exp\langle Z,h\rangle,\qquad
 U(h)=\Cov(M,\langle Z,h\rangle),\qquad
 V(h)=\sum_e\Ex f_{e,h}(s_e)^3 .
\]
The cubic at the quadratic fit admits a useful estimate independently of the
network model.

\begin{lemma}\label{lem:cubic}
Let $X_e$, $e\in E$, be independent, taking values in $S$, with $E,S$ finite.
Write $p_{es}=\Prb(X_e=s)$ and $\pi_i=p_{es}$ for $i=(e,s)$.
Suppose a real symmetric matrix $H$ on $E\times S$ satisfies
\[
  \sum_s p_{es}H_{i,(e,s)}=0,\qquad
  \sum_j\pi_jH_{ij}H_{kj}=H_{ik},\qquad
  |H_{ij}|\le a,\qquad 0<a\le1 .
\]
For $F_i=\sum_e H_{i,(e,X_e)}$, $T=\sum_i\pi_iH_{ii}$ and
$V=\sum_i\pi_i F_i^3$, we have
\[
                     \Ex V^2\le 300aT+(aT)^2 .
\]
\end{lemma}
\begin{proof}
Use $\langle f,g\rangle=\sum_i\pi_if_ig_i$ and
$(Pf)_j=\sum_i\pi_if_iH_{ij}$. The reproducing identity gives
$\|Pf\|^2=\langle f,Pf\rangle\le\|f\|^2$ by Cauchy's inequality.
Also $v_i=H_{ii}=\sum_j\pi_jH_{ij}^2\in[0,a]$.
For independent centered summands bounded by $a$, expansion gives
\[
 \Ex F_i^2=v_i,\quad |\Ex F_i^3|\le a v_i,\quad
 \Ex F_i^4\le a^2v_i+3v_i^2\le4a v_i .
\]
Indeed in the fourth moment only an individual fourth power or a pair of squares
survives. In particular $|\Ex V|\le aT$.

Use the product variance inequality
$\Var V\le\sum_e\Ex(V-G_e)^2$ for any $G_e$ depending only on the other coordinates.
To see it, average over one coordinate. The conditional variance costs at most
the corresponding squared residual. Apply induction to the average with all
remaining centers averaged over that coordinate too. Jensen's inequality bounds
the new squared residuals by the original ones in expectation.

For each $e$, put $k_i=H_{i,(e,X_e)}$, $Z=F-k$,
$q_e(i)=\Ex k_i^2$ and $G_e=\sum_i\pi_iZ_i^3$.
We have $0\le q_e(i)\le a^2$, $\sum_e q_e(i)=v_i$ and
$\|k\|^2=v_{(e,X_e)}$. Pointwise powers give
\[
 V-G_e=3A_e+3B_e+C_e,\quad
 A_e=\langle Z^2,k\rangle,\quad B_e=\langle Z,k^2\rangle,\quad
 C_e=\sum_i\pi_i k_i^3 .
\]
Cauchy's inequality gives $B_e^2\le a\sum_i\pi_iZ_i^2k_i^2$.
Independence of $Z$ and $k$ and $\Ex Z_i^2\le v_i$ yield
$\sum_e\Ex B_e^2\le a\sum_i\pi_iv_i^2\le aT$.
Also $|C_e|\le a v_{(e,X_e)}$, hence $\sum_e\Ex C_e^2\le aT$.

For $j=(e,s)$, averaging $F^2$ over $X_e$ gives $Z^2+q_e$.
Thus $(PZ^2)_j$ is the corresponding average of $(PF^2)_j$ less $(Pq_e)_j$.
Since $A_e=(PZ^2)_{(e,X_e)}$ and $Z$ omits $X_e$, Jensen's inequality gives
\[
 \sum_e\Ex A_e^2
 \le 2\Ex\|PF^2\|^2+2\sum_e\|Pq_e\|^2
 \le 2\sum_i\pi_i\Ex F_i^4+2\sum_i\pi_i\sum_e q_e(i)^2
 \le 10aT .
\]
The squared residual is at most $27A_e^2+27B_e^2+3C_e^2$.
Together with the mean bound this gives the claim.
\end{proof}

\begin{lemma}\label{lem:probability}
For $d\ge\log^{10}n$ the following bounds hold together with probability tending
to one.
\begin{align*}
 |\textstyle\sum_j Z_{ij}|&\le nx_i r,\qquad |z_j|\le dr,\qquad
 |t_*|\le\sqrt n\,d r,\\
 |M-\Ex M|&\le d^2 r^2,\qquad
 |\textstyle\sum_j x_j z_j|\le d^2r^2,\qquad q|t_*|\le d^2r^2 .
\end{align*}
If $d^3>n^2$, then on the same event in both designs
\[
 \|\Delta\|_\infty\le r,\qquad |U(\Delta)|\le d^2r^2,\qquad
 |V(\Delta)|\le\sqrt n/\log n .
\]
\end{lemma}
\begin{proof}
A sum of independent centered terms bounded in absolute value by $a$ with
total variance $O(a^2)$ exceeds $a\log^2 n$ in absolute value with
probability at most $2\exp(O(1)-\log^2 n)$. Apply $e^x\le1+x+x^2$ for
$|x|\le1$ at both signs of $1/a$. For the rows, columns, total, mutual count
and weighted column sum use respectively
\[
 nx_i/\sqrt d,\quad \sqrt d,\quad \sqrt{nd},\quad d,\quad d
\]
as $a$. Indeed singleton and mutual probabilities are $O(q)$ and $O(q^2)$,
and the weighted column sum has variance $O(q^2nd)=O(d^2)$. These bounds
and $q\le C$ suffice, since $dr^2=\log^4 n$.

For a vector $w$ in the full design range,
$\langle\xi,w\rangle$ has variance $\|w\|^2$ and independent centered
summands of size $O(\|w\|/\sqrt d)$ by Lemma~\ref{lem:geometry}.
The Riesz vectors of $\Delta_{ij}$ have norm $O(1/\sqrt d)$ by that lemma.
For $U(\Delta)$ the vector is the projection of the centered mutual indicator
in each block weighted by $\sqrt{p_e(s)}$. Its norm is $O(d)$. The same
exponential bound with $a=1/\sqrt d$ and $a=d$, followed by a union bound,
gives the desired inequalities.

In Lemma~\ref{lem:cubic} use the Gram matrix of
$P_{\mathcal D}\mathbf e_{e,s}/\sqrt{p_e(s)}$.
Its rows are centered on every block. The reproducing identity follows
by squaring the projection, the trace $T$ is at most $2n$, and the evaluation
bound gives $a=O(1/d)$. Here $F_{e,s}=f_{e,\Delta}(s)$.
Thus $\Ex V(\Delta)^2=O(n/d+n^2/d^2)$. For $d^3>n^2$ this is
$o(n/\log^2 n)$. Apply Markov's inequality.
\end{proof}

\subsection{Controlling the likelihood by feasible probabilities}
Let $G_{\mathcal D}$ be twice the supremum of the gain over the truth,
including a free change of reciprocity. At the true reciprocity write
\[
 G(h)=2\{\langle Z,h\rangle-B(h)\},\qquad
 Q(h)=2\langle Z,h\rangle-\|Rh\|^2 .
\]
Thus $L=G_{\F}-G_{\A}$. The arc and mutual statistics in a single dyad are
not collinear. This gives information even after fitting the arcs.

\begin{lemma}\label{lem:profile}
If $p,q',r,s\ge m\ge0$, then
\[
 p c^2+q'(a+c)^2+r(b'+c)^2+s(1-a-b'-c)^2\ge m/4 .
\]
For a quadratic profile of curvature $-A<0$, twice the gain satisfies $2ut-At^2\le u^2/A$.
\end{lemma}
\begin{proof}
The signed sum $-c+(a+c)+(b'+c)+(1-a-b'-c)$ equals one. Apply Cauchy's inequality. For
the profile subtract $(u-At)^2/A$ from $u^2/A$.
\end{proof}

The first inequality gives an order $q^2$ lower bound on the dyad variance of
the mutual indicator after any linear fit to the two arcs, since each state
has probability at least a constant times $q^2$. We will control the cost
of fitting the mutual parameter directly by changing the dyad probabilities.

\begin{lemma}\label{lem:residual}
Suppose $\|h\|_\infty=o(1)$, $h\in\mathcal D$, and at the tilt $h$ with true
reciprocity the following conditions hold.
\begin{itemize}
\item The arc means can be brought to the observed margins required by
$\mathcal D$ by adding $a_{ij}=O(q\alpha)$, $i\ne j$.
\item The expected mutual count is within $O(d^2\beta)$ of the observed count.
\end{itemize}
If $\alpha,\beta=o(1)$ are nonnegative, then
\[
 0\le G_{\mathcal D}-G(h)=O(nd\alpha^2+d^2\beta^2).
\]
The likelihood maximum is attained at finite parameters for all sufficiently large $n$.
For the quadratic gain, suppose the linearized arc means at $l\in\mathcal D$
can be corrected in the same manner by $O(q\alpha)$ per arc. Then
$0\le Q_{\mathcal D}-Q(l)=O(nd\alpha^2)$.
\end{lemma}
\begin{proof}
Spread the residual mutual count equally over the dyads, assigning $m=O(q^2\beta)$
per dyad. Add to the tilted probabilities $p$ the vector
\[
 \delta=(-a_{ij}-a_{ji}+m,\ a_{ij}-m,\ a_{ji}-m,\ m).
\]
This preserves the total and makes all required statistics correct in
expectation. The tilted probabilities are bounded below by constants times
$1,q,q,q^2$, respectively. Hence $p+\delta$ is strictly positive. For any
other fit $p'$ the increase in log likelihood on the data is the increase
in expectation under the corrected product law. Per dyad it is at most
\[
 \sum_s(p_s+\delta_s)\log\frac{p_s+\delta_s}{p_s}
 \le\sum_s\frac{\delta_s^2}{p_s}
 =O(q\alpha^2+q^2\beta^2)
\]
by nonnegativity of relative entropy and $\log x\le x-1$.
This proves the bound.

For attainment, a nonzero parameter direction in the centered design cannot
make the sufficient statistic constant on all graphs. Comparing singleton
graphs with the empty graph forces every off-diagonal arc change to vanish.
Lemma~\ref{lem:geometry} then forces all arc coefficients to vanish. A mutual
pair determines the remaining coefficient. Since the corrected law has full
support, the observed linear statistic lies strictly below the maximum in
each unit direction. The minimum gap is positive by compactness at fixed $n$.
The log likelihood therefore tends to minus infinity at infinity.

For the quadratic consider an additional shift $w\in\mathcal D$. By
Lemma~\ref{lem:geometry} the improvement is bounded by
\[
 2\sum_{i\ne j}a_{ij}w_{ij}-\|Rw\|^2
 \le O(\sqrt{nd}\,\alpha)\|Rw\|-\|Rw\|^2 .
\]
Use the scalar quadratic inequality in Lemma~\ref{lem:profile}.
\end{proof}

\subsection{Two expansions of one dyad}\label{sec:dyad}
We need a cubic expansion at the true covariance and a comparison in which
the entire Poisson contribution cancels. Here the notation is local to a dyad.
Fix a dyad with odds $x,y$ and mutual factor $b$.
Write $A,B,M$ for the probabilities of the first singleton, the second singleton
and the mutual state. For $x,y\in[cq,Cq]$, $c\le b\le C$, $0<q\le C$,
\[
 S=A+B+M=O(q),\quad M=O(q^2),\quad
 A-x=-xS,\quad B-y=-yS,\quad M-bxy=-bxyS .
\]
For $|u|,|v|\le r\le1$, the logit perturbation $h$ takes values $u,v,u+v,0$.
Put $m=\Ex h$, $Z=\Ex e^h=1+W$, $P=\log Z-m$, $Q=\Var h$ and
$R_j(z)=e^z-\sum_{\ell<j}z^\ell/\ell!$.
We have $Z\ge1/9$, $|m|+|W|=O(qr)$ and $W-m=O(qr^2)$.
Use $\exp(1)<3$ and the mean value bound $|R_j(z)|\le81|z|^j$ for $|z|\le4$
and $1\le j\le4$. The tilted singleton probabilities are bounded below by a constant
times $q$, the mutual probability by a constant times $q^2$, and the empty
probability by a positive constant.

For an indicator $I$ of an arc or the mutual event put $p=\Ex I$,
$G=\Ex(Ie^h)/Z-p$ and $D=\Cov(I,h)$. The identity
\[
             Z(G-D)=\Ex[I R_2(h)]-p(W-m)-D W
\]
gives $G-D=O(pr^2)$ since $|D|\le4pr$ and $W=O(r)$.
For the first arc,
\[
 \begin{aligned}
 D-xu&=(A-x)u+M(u+v)-pm,\\
 Z(G-xR_1(u))&=(A-x)R_1(u)+MR_1(u+v)-pW-xR_1(u)W .
 \end{aligned}
\]
Both differences are $O(q^2r)$. For the mutual indicator,
$D-bxy(u+v)=(M-bxy)(u+v)-Mm=O(q^3r)$.

To expand at the true covariance, center $h$ first.
For $t=h-m$ and $w=\Ex R_2(t)$ we have $0\le w=O(Q)$ and
$P=\log(1+w)$. Also $Q\le4Sr^2$ and $\Ex|R_4(t)|=O(r^2Q)$.
Since $|\log(1+w)-w|\le w^2$,
\[
                   2P-Q-\tfrac13\Ex t^3=O(qr^4).
\]
For comparison with independent Poisson cells, use the uncentered expansion
\[
\begin{aligned}
 &2\{P-xR_2(u)-yR_2(v)\}-(Q-xu^2-yv^2)\\
   &\qquad=2\{\log(1+W)-W+W^2/2\}-(W-m)(W+m)\\
   &\qquad\quad+2\{(A-x)R_3(u)+(B-y)R_3(v)+MR_3(u+v)\}.
\end{aligned}
\]
The expression in the first braces on the right is at most $9|W|^3$ in
absolute value, by bounding its derivative $W^2/(1+W)$ along the segment
from zero. The entire difference is $O(q^2r^3)$.

These estimates apply also at any fixed multiple of $r$ when $n$ is large.
In particular there is no small-odds assumption in the cubic expansion.

\subsection{The independent Poisson calculation}
For the comparison define
\[
 B_0(h)=\sum_{ij}x_i(e^{h_{ij}}-1-h_{ij}),\qquad
 G_0(h)=2\langle Z,h\rangle-2B_0(h),\qquad
 Q_0(h)=2\langle Z,h\rangle-\sum_{ij}x_i h_{ij}^2 .
\]
These expressions include the diagonal. The Poisson calculation applies to
nonnegative margins even when some individual cells are negative.

For nonnegative row and column margins $u_i,v_j$ of equal total $S>0$, write
\[
 \obj(r,t)=\sum_i u_i\log r_i+\sum_jv_j\log t_j
                  -\Big(\sum_i r_i\Big)\Big(\sum_j t_j\Big).
\]
The factors are nonnegative and positive at positive margins. Use $0\log 0=0$. The
common rescaling of $r$ and inverse rescaling of $t$ allow $\sum_jt_j=n$.

\begin{theorem}\label{thm:fit}
Put $m=S/n$, $R_i=u_i/n$ and $T_j=v_j/m$. With $t_j=1$ the maximum of $\obj$ occurs at
$R$. With $\sum t_j=n$ it occurs at $(R,T)$. For any $d>0$,
\[
 2\{\obj(R,T)-\obj(R,\mathbf1)\}
 =\sum_jD_m(v_j)=\sum_jD_d(v_j)-D_{nd}(S).
\]
\end{theorem}
\begin{proof}
For $y\ge0$, $a>0$, the maximum of $y\log x-ax$ occurs at $y/a$, by concavity or
directly when $y=0$. Apply this to rows with $a=n$ and to columns with $a=m$, since the
column penalty $m\sum t_j$ is fixed and $\sum T_j=n$. Substitution gives the first
identity. Subtracting the deviances leaves $2(v_j\log(m/d)+d-m)$, also at zero. Sum to
obtain the second.
\end{proof}

\begin{lemma}\label{lem:quadratic}
For $t_*=\sum_j z_j$, put $r_d(z)=D_d(d+z)-z^2/d$ on $z\ge-d$. Then
\[
 \sum_j (z_j-t_*/n)^2/d=\sum_j z_j^2/d-t_*^2/(nd),
\]
and for $z_j\ge-d$,
\[
 \sum_j D_d(d+z_j)-D_{nd}(nd+t_*)-\sum_j(z_j-t_*/n)^2/d
  =\sum_j r_d(z_j)-r_{nd}(t_*).
\]
\end{lemma}
\begin{proof}
Expand the first square and substitute the definition of $r_d$.
\end{proof}

Take the array $x_i+Z_{ij}$ on the full square. Write
\[
 a_i=\frac{\sum_j Z_{ij}}{nx_i},\qquad c_j=\frac{z_j}{d},\qquad t=\frac{t_*}{nd}.
\]
On the event of Lemma~\ref{lem:probability} these numbers are at most $r$ in
absolute value. In the full model use
\[
 h_{ij}=\log(1+a_i)+\log(1+c_j)-\log(1+t),\qquad
 l_{ij}=a_i+c_j-t .
\]
In the sender model keep just the first term in each expression. These
are shifts of the arc logits, independent of how their coefficients are centered.
Then $h$ maximizes $G_0$ and $l$ maximizes $Q_0$. Indeed
$x_i(e^{h_{ij}}-1)$ and $x_i l_{ij}$ have the required margins of $Z$
in their respective designs. Moreover
\begin{equation}\label{eq:proxy}
 \|h\|_\infty+\|l\|_\infty=O(r),\qquad \|h-l\|_\infty=O(r^2).
\end{equation}

By Theorem~\ref{thm:fit} the difference of the maximized Poisson values
is the sum of the column deviances less the total deviance. In the
quadratic problem the centered column space is orthogonal to rows for
the weights $x_i$, so the gain from adding columns is
$\sum_j(z_j-t_*/n)^2/d$. Thus Lemma~\ref{lem:quadratic} gives
\begin{equation}\label{eq:reduction}
 [G_0(h)-Q_0(l)]_{\F}-[G_0(h)-Q_0(l)]_{\A}
       =\sum_j r_d(z_j)-r_{nd}(t_*).
\end{equation}
Here $|r_{nd}(t_*)|\le t_*^2/(nd)\le d r^2$ by
$0\le D_s(y)\le 2(y-s)^2/s$ for $y\ge0$, which follows from $\log x\le x-1$.

\subsection{From the quadratic gain to the likelihood ratio}
The following scalar bounds separate the errors at two fits.

\begin{lemma}\label{lem:remainder}
If $|2b'-u|\le R$ and $|u-v|\le M'$, then $|-2b'+v|\le M'+R$.
For $p\ge0$, $|p-p'|\le x$, $|a-b'|\le E$ and $|b'|\le L'$ one has $|pa-p'b'|\le pE+xL'$.
\end{lemma}
\begin{proof}
Apply the triangle inequality to $(v-u)+(u-2b')$ and $p(a-b')+(p-p')b'$.
\end{proof}

Extend $r_d$ outside $[-d/2,d/2]$ by the quadratic Taylor polynomial at the
nearer endpoint and denote the extension by $g_d$. Put
\[
 \mathcal R=\begin{cases}\sum_j g_d(z_j),&d^3\le n^2,\\0,&d^3>n^2.\end{cases}
\]

\begin{lemma}\label{lem:expansion}
For $d\ge\log^{10} n$ the likelihood ratio has the expansion
\begin{equation}\label{eq:transfer}
                  L=Q+\mathcal R+\op(\sqrt n).
\end{equation}
Both model fits are finite with probability tending to one.
\end{lemma}
\begin{proof}
Work on the event of Lemma~\ref{lem:probability}. If $d^3>n^2$, use
$h=\Delta$ in each design. The linearized arc means satisfy the margin
equations exactly by projection. The estimates of Section~\ref{sec:dyad}
give errors $O(qr^2)$ per arc relative to those means and
$O(d^2r^2)$ for the mutual sum relative to $\Ex M+U(\Delta)$. Thus
Lemma~\ref{lem:residual} gives a finite maximizer and, by the cubic expansion,
\[
 G_{\mathcal D}-Q_{\mathcal D}
  =G(\Delta)-Q(\Delta)+O(ndr^4)
  =-\tfrac13 V(\Delta)+O(ndr^4).
\]
Since $ndr^4\le n^{1/3}\log^8 n$, this is $o(\sqrt n)$.

Suppose $d^3\le n^2$, so $q\le r$. Take $h,l$ from \eqref{eq:proxy}.
The true arc mean change at $h$ differs from $x_i(e^{h_{ij}}-1)$ by
$O(q^2r)$ on each off-diagonal cell. The same bound compares the linearized
change at $l$ with $x_i l_{ij}$. The missing diagonal terms $b_i$ in either
grid are $O(qr)$. To restore their row and column sums, add
\[
        \frac{b_i+b_j-\sum_k b_k/(n-1)}{n-2}\qquad(i\ne j).
\]
Summing verifies the margins and the entries are $O(qr/n)=O(q^2r)$.

For the mutual mean, Section~\ref{sec:dyad} and \eqref{eq:proxy} give
the change on one dyad as
$b x_i x_j(l_{ij}+l_{ji})+O(q^3r+q^2r^2)$.
The full-square sum $\sum_{ij} b x_i x_j l_{ij}$ equals
$b\sum_j x_j z_j$ in the full model and $bq t_*$ in the sender model,
by the fitted margins. The diagonal costs $O(nq^2r)$. Thus the error in
the mutual count is $O(d^2r^2)$ by Lemma~\ref{lem:probability}.
Apply Lemma~\ref{lem:residual} with $\alpha=qr$, $\beta=r^2$ up to constants.
The fits are finite and
\[
 G_{\mathcal D}-Q_{\mathcal D}=G(h)-Q(l)+O(nd q^2r^2+d^2r^4).
\]

It remains to replace $G(h)-Q(l)$ by $G_0(h)-Q_0(l)$. The linear terms
cancel. On each dyad the difference between the centered log partitions,
doubled, agrees with the difference of the quadratic penalties at $h$ up
to $O(q^2r^3)$ by Section~\ref{sec:dyad}. The latter quadratic difference
has coefficients $O(q^2)$ by the covariance comparison there. Changing
its argument from $h$ to $l$ costs $O(q^2r^3)$ by \eqref{eq:proxy} and
Lemma~\ref{lem:remainder}. Each missing diagonal costs $O(qr^2)$.
After summation and subtraction of the two designs, \eqref{eq:reduction}
gives
\[
 L-Q=\sum_j r_d(z_j)+O(nd q^2r^2+d^2r^3+dr^2).
\]
The error is $O(n^{1/3}\log^8 n)$ and $g_d(z_j)=r_d(z_j)$ here.
\end{proof}

\subsection{Coupling to a Poisson square}\label{sec:couple}
The same coupling will center the column remainder at large degrees and give
the entire likelihood gain up to a negligible error at small degrees.

\begin{lemma}\label{lem:couple}
There is a coupling with independent $Y_{ij}\sim\Pois(x_i)$ on the full square,
independent across distinct unordered dyads and diagonal cells, with
\[
 \Ex|X_{ij}-Y_{ij}|=O(q^2)\quad(i\ne j),\qquad
 \Ex\sum_{ij}|X_{ij}-Y_{ij}|=O(d+d^2).
\]
The column sums $Y_j=\sum_iY_{ij}$ are independent with law $\Pois(d)$.
\end{lemma}
\begin{proof}
In a cell of mean $x$ couple a default bit of probability $p$ to
$\mathbf1_{\{Y>0\}}$ of probability $s=1-e^{-x}$. If $p\le s$, retain
a positive bit with probability $p/s$. Otherwise turn a zero into one with
probability $(p-s)/(1-s)$. Use independent inputs in all cells.
In dyad $i<j$ use the default bit with success probability given
by \eqref{eq:arc} for $X_{ij}$. When it vanishes use the default bit of probability
$x_j/(1+x_j)$ for $X_{ji}$. When it is one, use a fresh independent bit
of probability $bx_j/(1+bx_j)$ for $X_{ji}$. These are the required
conditional probabilities.

Off the diagonal the default probability is $x+O(q^2)$, so the probability
of a bit at a zero count is $O(q^2)$. The exceptional draw has probability
$O(q)$ of being used and then $O(q)$ of being one. Thus
$\Ex|Y-X|=x-\Ex X+2\Prb(Y=0,X=1)=O(q^2)$ off the diagonal. Loops cost
$d$ in total. The column assertion follows by summing independent Poisson counts.
\end{proof}

\begin{lemma}\label{lem:centering}
For $d\ge\log^{10}n$,
\[
          \Ex\{\mathcal R-n(\phi(d)-1)\}^2=O(n/\sqrt d).
\]
\end{lemma}
\begin{proof}
For $d^3>n^2$ use $|\phi(d)-1|=O(1/d)$ from Lemma~\ref{lem:bias}
below. Otherwise put $g=g_d$, $w=\sqrt d$. For any partial sum $S$ of
centered entries in one column, taking one of the coupled variables per
cell, $\Ex\exp(|S|/w)=O(1)$. Indeed each log moment generating function
at $|t|\le1$ is bounded by $\lambda(e^t-1-t)\le\lambda t^2$ for the
corresponding mean $\lambda$. The cells are independent within a column and
the means sum to $O(d)$. Use both signs of $1/w$. In particular
$\Ex|S|^k=O_k(w^k)$ for every fixed positive integer $k$.

With $u$ the projection of $z$ on $[-d/2,d/2]$,
\[
 g''(z)=2/(d+u)-2/d,\qquad |g''(z)|\le4|z|/d^2.
\]
Both $g$ and $g'$ vanish at zero, so
$|g'(z)|\le4z^2/d^2$, $|g(z)|\le4|z|^3/d^2$.
Consequently $F_j=g(z_j)$ satisfies $\Ex F_j^2=O(1/d)$.
For $j\ne k$ replace $X_{kj}$ by zero without changing its centering,
obtaining $F_j^0$, and define $F_k^0$ similarly. The only shared dyad
gives
\[
 \Cov(F_j,F_k)=\Cov(F_j-F_j^0,F_k-F_k^0).
\]
If $S$ omits that entry then
$(F_j-F_j^0)^2\lesssim d^{-4}(1+|S|^4)X_{kj}$. Its expectation is
$O(q/d^2)$ by independence. Hence $\Var\mathcal R=O(n/d)$.

For the mean replace centered column entries successively by the
centered Poisson cells of Lemma~\ref{lem:couple}. In one replacement write
$u=X-\Ex X$ and $v=Y-\Ex Y$. The pair is independent of the remaining sum $S$.
Subtract $g'(S)(u-v)$, of expectation zero. Twice applying the mean value
theorem gives
\[
 |g(S+u)-g(S+v)-g'(S)(u-v)|
 \le 4d^{-2}(1+|S|)(1+|u|+|v|)^2|u-v|.
\]
For $Y\le1$ the last two factors cost $O(|X-Y|+|\Ex X-\Ex Y|)$.
For $Y\ge2$ they cost $O(Y^2(Y-1))$, whose expectation is
$O(x^2(x+2))$ at mean $x$. The total error per column is
$O((nq^2+q)(1+w)/d^2)=O(w/n)$.

For the resulting $z=Y_j-d$, the error from extending the remainder is
$O(|z|^3/d^2)$ on $|z|\ge d/2$ and zero elsewhere. On this tail
$|z|/(2w)\ge w/4\ge\log n$ eventually. Thus the error is bounded by
$O(e^{|z|/w}/(nw))$. The unextended Poisson remainder has expectation
$\phi(d)-1$ by Lemma~\ref{lem:mean} and the Poisson variance.
The bias in the sum is $O(w)$, giving the second moment
$O(n/d+d)=O(n/\sqrt d)$.
\end{proof}

\subsection{A trial law with the prescribed margins}\label{sec:trial}
The local expansion used positive margins. In sparse networks we instead bound the
likelihood at every parameter by matching its sufficient statistics in a probability
law on the dyads. The full-square Poisson fit suggests the arc probabilities. When
mutual pairs are absent, it suffices to
redistribute the diagonal mass. For prescribed mutual pairs we will
exclude further positions.

Write $u_i$ for observed row sums and $v_j$ for observed column sums in $\F$. For $\A$
use $v_j=N/n$ throughout the comparison at fixed margins. This is permissible because
all its column factors equal one. When $N>0$ put
\[
 R_i=u_i/n,\qquad T_j=nv_j/N,\qquad z_{ij}=R_iT_j,\qquad S_0=\sum_i u_iv_i.
\]
Thus $T_j=1$ in $\A$. In both cases $\obj(R,T)$ is the corresponding Poisson optimum.

\begin{lemma}\label{lem:margin}
The product fit satisfies
\[
 \sum_{i\ne j}z_{ij}z_{ji}=(S_0/N)^2-\sum_i z_{ii}^2,\qquad
 \sum_{ij}z_{ij}^2=\frac{\sum_i u_i^2}{N}\frac{\sum_j v_j^2}{N}.
\]
\end{lemma}
\begin{proof}
The reverse product is $z_{ii}z_{jj}$. Factor the sums and remove the diagonal from the first.
\end{proof}

\begin{lemma}\label{lem:loopless}
Write $\xi_i=u_i/N$, $\zeta_i=v_i/N$ and assume that all these fractions are at most
$\gamma\le1/4$. Put
\[
 g_i=1-\xi_i-\zeta_i,\qquad C_0=\sum_i\frac{\xi_i\zeta_i}{g_i},\qquad
 H_{ij}=\frac{1+\zeta_i/g_i+\xi_j/g_j}{1+C_0}.
\]
Then $1-2\gamma\le H_{ij}\le1+4\gamma$. The array $y_{ij}=z_{ij}H_{ij}$ off the
diagonal and $y_{ii}=0$ has row sums $u$ and column sums $v$. In any array with these
row sums and column sums proportional to $v$, the proportionality factor is one.
\end{lemma}
\begin{proof}
We have $g_i\ge1/2$ and $0\le C_0\le2\gamma$, giving the stated bounds. The row sum is
$u_i/(1+C_0)$ times
\[
 (1-\zeta_i)(1+\zeta_i/g_i)+C_0-\zeta_i\xi_i/g_i=1+C_0 .
\]
Exchange $\xi$ and $\zeta$ for the columns. The total mass of the array is $N$ in
either order of summation, giving the last assertion.
\end{proof}

The same logarithmic inequality controls the cost of the empty dyad and the sign of the
kernel used below to evaluate the bias.

\begin{lemma}\label{lem:kernel}
For $0<x<1$ one has $-\log(1-x)>2x/(2-x)$. Consequently
\[
 h(t)=
 \begin{cases}
  1/t-1/(-\log(1-t)),&0<t<1,\\
  1/t,&t\ge1
 \end{cases}
\]
is greater than $1/2$ for $0<t<2$ and less than $1/2$ for $t>2$.
\end{lemma}
\begin{proof}
The difference vanishes at zero and has derivative $x^2/((1-x)(2-x)^2)$. Take
reciprocals for $t<1$ and compare $1/t$ with $1/2$ elsewhere.
\end{proof}

\subsection{Bounds for the likelihood supremum}
Write $\ell(r,t,a)$ for the log likelihood with reciprocity factor $a$. The odds of arc
$ij$ given the absence of $ji$ are $r_i t_j$. Positive factors are unrestricted, with
$t_j=1$ in $\A$. Any product fit in
$\F$ can be rescaled to obey the original centering convention. For a square array $w$
define the difference of the two log partitions by
\[
 \gap(w,a)=\sum_{ij}w_{ij}-\sum_{i<j}\log(1+w_{ij}+w_{ji}+a w_{ij}w_{ji}).
\]
For each unordered pair abbreviate $z=z_{ij}$, $z'=z_{ji}$, $U=zH_{ij}$, $V=z'H_{ji}$,
and take $m=B U V$ with $B\ge0$. Define
\[
 E_{ij}=z(H_{ij}-1)^2+z'(H_{ji}-1)^2
              +m(1+\log B)+(U+V)^2/2+(U+V)^3.
\]
Products with zero weight use the previous convention, in particular at $B=0$.

\begin{theorem}\label{thm:likelihood}
For positive parameters, with $w_{ij}=r_i t_j$,
\[
 \ell(r,t,a)=\obj(r,t)+M\log a+\gap(w,a),\qquad
 \ell(r,t,1)\ge\obj(r,t).
\]
Suppose that $z_{ij}=R_iT_j$ and the off-diagonal $y_{ij}=z_{ij} H_{ij}$, with $R,T,H$
nonnegative, have margins $u,v$ and $\sum_{i<j}B y_{ij}y_{ji}=M$. If $U+V\le1/2$ and
$BU,BV\le1$ on every pair, then
\begin{equation}\label{eq:upper}
 \ell(r,t,a)\le\obj(R,T)+\sum_i z_{ii}+\sum_{i<j}E_{ij}.
\end{equation}
\end{theorem}
\begin{proof}
The identity follows by subtraction. At $a=1$ the dyad normalizer factors, so
$\log(1+x)\le x$ gives the lower bound.

Write $x=w_{ij}$, $x'=w_{ji}$. On each dyad use the trial probabilities
\[
 (1-U-V+m,\ U-m,\ V-m,\ m).
\]
They are nonnegative and sum to one. Nonnegativity of relative entropy against the
fitted distribution gives
\begin{align*}
 &U\log x+V\log x'+m\log a-\log(1+x+x'+axx')\\
 &\qquad\le \sum_{\text{cells}} p\log p
 \le U\log z+V\log z'-z-z'+E_{ij},
\end{align*}
where $p$ runs over the trial probabilities. For the last inequality the nonempty cells
contribute at most $U\log U+V\log V+m\log B$, by bounding the singleton logarithms by
$\log U$ and $\log V$. Put $p_*=U+V-m$. By Lemma~\ref{lem:kernel},
\[
 (1-p_*)\log(1-p_*)+p_*
 \le\frac{p_*^2}{2-p_*}\le p_*^2/2+p_*^3 .
\]
Finally $U\log U-U\le U\log z-z+z(H_{ij}-1)^2$ follows from $\log H_{ij}\le H_{ij}-1$,
and likewise for $V$. If a margin vanishes, the corresponding logarithms have zero
weight. For $B=0$ the mutual term vanishes by continuity.

Sum the dyad inequalities. The matching margins give the observed linear terms on the
left and the Poisson linear terms for $(R,T)$ on the right. Including the omitted
diagonal in the Poisson penalty costs $\sum_i z_{ii}$, proving \eqref{eq:upper}.
\end{proof}

In particular the supremum is at least $\obj(R,T)$ for the Poisson factors, even when
some vanish. Approximate zero factors by positive factors at fixed $a=1$. Their
logarithms have coefficient zero.

\subsection{Fixing mutual pairs}
At small degrees we can pay for every observed mutual pair outright.
The remaining arcs must avoid both orientations of those pairs as well as
the diagonal. We give a bound that works also for very small totals.

\begin{lemma}\label{lem:balance}
Let $u,v$ be nonnegative margins of total $T\ge12h$ with $h>0$.
Let $F$ be forbidden positions with
$\sum_{j:(i,j)\in F}v_j\le h$ in every row and
$\sum_{i:(i,j)\in F}u_i\le h$ in every column.
There is a nonnegative array $y$ of margins $u,v$ vanishing on $F$ with
\[
   |y_{ij}-z_{ij}|\le (4h/T)z_{ij}\qquad((i,j)\notin F),
   \qquad z_{ij}=u_iv_j/T.
\]
\end{lemma}
\begin{proof}
The total forbidden mass is at most $h$. For $(i,j)\in F$ choose as donors
all $(a,b)$ for which $(a,b),(i,b),(a,j)$ are allowed. Each restriction
loses at most $h$ of mass, so the donor mass $W_{ij}$ is at least $T/2$.
For every donor move $z_{ij}z_{ab}/W_{ij}$ from each of $(i,j),(a,b)$
to each of $(i,b),(a,j)$. Use the original array throughout and add the
changes. Margins are preserved and all forbidden entries become zero.

An allowed donor loses at most $(2h/T)z_{ab}$. The credits to an allowed
$(i,b)$ from its row are at most
\[
 (2/T)\Big(\sum_{j:(i,j)\in F} z_{ij}\Big)\Big(\sum_a z_{ab}\Big)
 \le (2h/T)z_{ib}.
\]
The column credits obey the same bound. This proves both assertions.
\end{proof}

\begin{lemma}\label{lem:fixed}
For every observed graph, if $\Delta$ bounds all row and column counts, then
for every $d>0$,
\[
 \left| L-\left(\sum_jD_d(v_j)-D_{nd}(N)\right)\right|
 \le 48((1+\Delta)^2+M)(1+\log n).
\]
Here $v_j$ are the observed column counts.
\end{lemma}
\begin{proof}
For the empty graph both likelihood suprema are zero by letting the odds
tend to zero at unit reciprocity, and the Poisson difference is zero.
Suppose $N>0$. Let $f(x)=x\log x$, $f(0)=0$, and $h=(1+\Delta)^2$. In either design
the Poisson optimum $\Pi$ from Theorem~\ref{thm:fit} satisfies
\[
 \Pi_{\F}=\sum_i f(u_i)+\sum_j f(v_j)-f(N)-N,\qquad
 \Pi_{\A}=\sum_i f(u_i)-N\log n-N .
\]
We prove $0\le\sup\ell-\Pi\le24(h+M)(1+\log n)$.
The lower bound follows from Theorem~\ref{thm:likelihood}.
If $T=N-2M<12h$, use $\ell\le0$ and $\Pi\ge-N(1+2\log n)$,
since $f$ is nonnegative on integers and $N\le n^2$.

Otherwise remove both arcs of each mutual pair. The resulting margins
$u',v'$ are at most $\Delta$. For the sender fit use $v'_j=T/n$.
Forbid the diagonal and both orientations of every removed pair.
Each row and column forbids at most $1+\Delta$ positions.
Apply Lemma~\ref{lem:balance} to $z_{ij}=u'_iv'_j/T$. On allowed
cells $y_{ij}=z_{ij}H_{ij}$ with $|H_{ij}-1|\le4h/T$, and on every
remaining dyad $U+V=y_{ij}+y_{ji}\le 8h/(3T)\le1/2$.

The observed mutual pairs have nonpositive log probabilities. On each
remaining dyad use the entropy inequality in the proof of
Theorem~\ref{thm:likelihood} with $B=0$. The trial law reproduces the
residual linear terms. The missing Poisson penalty costs at most $h$,
the squared relative errors cost at most $16h^2/T$, and
$\sum_{i<j}(U+V)^2\le8h/3$. Since $(U+V)^2/2+(U+V)^3\le(U+V)^2$,
the log likelihood is at most the residual Poisson optimum plus $5h$.

The change in the full Poisson optimum is at most $f(N)-f(T)+2M$
since $f$ is nondecreasing on the nonnegative integers. This is at most
$2M(2+\log N)\le4M(1+\log n)$. In the sender design the change is at
most $2M(1+\log n)$. Taking twice the difference proves the claim.
\end{proof}

For $d<\log^{10} n$ use the Poisson square of Lemma~\ref{lem:couple}.
Let $E=\sum|X_{ij}-Y_{ij}|$, $u_i^Y=\sum_j Y_{ij}$ and put
\[
 H=E+M+n^{-1}\sum_i\{(u_i^Y-nx_i)^6+(Y_i-d)^6\}.
\]
The sixth centered moment of a Poisson variable of mean $x$ is
$15x^3+25x^2+x$, by differentiating its moment generating function.
Thus $\Ex H=O(d+d^2+d^3)$. With probability tending to one $H\le n^{1/5}$.
On this event each Poisson margin differs from its mean by at most $n^{1/5}$,
so all observed margins are at most $3n^{1/5}$ eventually. Both totals are at most
$n^3$. By the finite differences of $f$ on this range, changing the column
vector from $v$ to $Y$ changes the Poisson gain $2(\sum_j f(v_j)-f(N)+N\log n)$
by at most $14(1+\log n)E$. Lemma~\ref{lem:fixed} gives
\begin{equation}\label{eq:independent}
 L=\sum_j D_d(Y_j)-D_{nd}\Big(\sum_jY_j\Big)+\op(\sqrt n).
\end{equation}
Indeed the error on the event is $O(n^{2/5}(1+\log n))$. The total
deviance has expectation at most two by the quadratic bound. Thus $L/n\to0$
in probability for $d\to0$, since $\phi(d)\to0$ as shown below.

There is also a direct estimate for bounded $nd$. In the sender model use
odds $1/n^2$ and reciprocity factor one, giving
\begin{equation}\label{eq:tiny}
                  0\le L\le 4N\log n+2 .
\end{equation}
Here $\log(1+1/n^2)\le1/n^2$, and $N$ is tight by \eqref{eq:arc}.

\subsection{The Poisson mean and variance}
To exclude a chi-square limit at bounded positive degrees one must allow the leading
mean of $L$ to be exactly right. We locate the exceptional value and show that the
variance then differs.

\begin{lemma}\label{lem:mean}
For $Y\sim\Pois(d)$ with $d>0$, the series for the mean deviance converges and
\[
 \phi(d)=2d(\Ex\log(Y+1)-\log d).
\]
For $v,c\in\RR$ the minimum of $v-2ac+a^2d$ is $v-c^2/d$ at $a=c/d$.
\end{lemma}
\begin{proof}
The bound $\log(Y+1)\le Y$ gives integrability. In the absolutely convergent
expectation of $Y\log Y$ shift the index by one and use $k\Prb(Y=k)=d\Prb(Y=k-1)$. The
excess in the quadratic is $(c-ad)^2/d$.
\end{proof}

Thus $\phi(d)\to0$ as $d\downarrow0$. Differentiation of the locally uniformly
convergent Poisson series gives $\Cov(D_d(Y),Y)=d\phi'(d)$ since
$\Ex\,\partial_dD_d(Y)=0$. By Lemma~\ref{lem:mean}, $s^2$ is the variance of
$D_d(Y)-\phi'(d)(Y-d)$. It is strictly positive since $D_d$ is not affine on the
support. The moment functions are smooth for positive $d$.

The integral for the logarithm of a ratio, with $h$ from Lemma~\ref{lem:kernel}, gives
\[
 \phi(d)=2d\int_0^\infty e^{-dt}h(t)\,dt.
\]
Indeed the difference of exponentials before division by $u$ is
$e^{-du}-e^{-u}\exp(d(e^{-u}-1))$. Interchange with expectation is legitimate by the
finite expected absolute log ratio (the integrand before averaging has constant sign
for fixed $Y$). Substitute $t=1-e^{-u}$ in the second term with common lower cutoff
$\epsilon$ and let $\epsilon\downarrow0$. The cutoff discrepancy is $O(\epsilon)$.

The integral shows why the bias can change sign at most once. Indeed
$e^{2d}(\phi(d)-1)/(2d)$ is the integral of $e^{(2-t)d}(h(t)-1/2)$, strictly increasing
in $d$ on both sides of $t=2$. To estimate the derivative and the error in the leading
term we use the Poisson series.

\begin{lemma}\label{lem:ends}
The Poisson mean satisfies $\phi(9/20)<1<\phi(1/2)$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:mean} and $1+y\le2^y$ for integer $y\ge0$ at the lower endpoint. At
the upper endpoint retain $Y=1,2,3$ in the logarithm expectation. The resulting bounds
are
\begin{align*}
 \phi(9/20)&\le\tfrac9{10}(0.799+\tfrac9{20}\,0.6932)=0.999846,\\
 \phi(1/2)&\ge0.693+0.606\left((\tfrac12+\tfrac1{24})0.693+\tfrac{109}{800}\right)
             =1.00304475 .
\end{align*}
Here $\log(20/9)<0.799$ and $\log 2<0.6932$ follow from the exponential series through
degree six. The alternating series through degree five gives $e^{-1/2}>0.606$. For
$\log 2>0.693$ and $\log 3>1.09$ use the first four terms of the series for
$2\operatorname{arctanh} x$ at $1/3$ and $1/2$.
\end{proof}

Put $g(d)=(\phi(d)-1)/(2d)$. For $u\ge0$ define
\[
 T(u)=\frac12\left(u+\frac{u}{1+u}\right)-\log(1+u),
 \qquad T_k=T(1/(k+1)).
\]
The derivative is $u^2/(2(1+u)^2)$, so $T_k>0$. Differentiating the series for
$\Ex\log(Y+1)$ in $d$ gives $\Ex\log((Y+2)/(Y+1))$. Local uniform convergence of the
differentiated series follows from the factorial denominators. Collecting coefficients
in $d^2 e^d g'(d)$ gives
\begin{equation}\label{eq:slope}
 d^2 e^d g'(d)=\frac{1-d}{2}-\sum_{k\ge0}\frac{d^{k+2}}{k!}T_k .
\end{equation}
Indeed the logarithmic term contributes $\log((k+2)/(k+1))/k!$ at degree $k+2$, while
$(1/2-d)e^d$ contributes $1/(2(k+2)!)-1/(k+1)!$.

\begin{lemma}\label{lem:unique}
The function $\phi$ is differentiable on $(0,\infty)$ and $d^2 e^d g'(d)$ is strictly
decreasing there. There is a unique $d_*\in(9/20,1/2)$ with $\phi(d_*)=1$. Its
derivative $\phi'(d_*)$ is positive and $\phi(d)-1$ has the sign of $d-d_*$ for every
$d>0$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:mean} and~\eqref{eq:slope} give the derivative assertions on the open
half-line. If $g(d)\le0$ and $g'(d)\le0$, then $g$ is strictly decreasing to the right
of $d$. This contradicts $g(x)\ge-1/(2x)$ as $x\to\infty$, which follows from
nonnegativity of deviance. Thus $g'(d)>0$ wherever $g(d)\le0$, and~\eqref{eq:slope}
forces $g'$ to be positive at every smaller argument as well. Lemma~\ref{lem:ends}
gives a zero by continuity. There cannot be two zeros since $g$ is strictly increasing
up to any zero. At the crossing $\phi'(d_*)=2d_*g'(d_*)>0$. The strict signs follow by
continuity.
\end{proof}

\begin{lemma}\label{lem:bias}
For every $d>0$ one has $|g(d)|\le 1/(2d)$, so $g(d)\to0$ as $d\to\infty$. Moreover,
\begin{equation}\label{eq:phi}
 \left|\phi(d)-1-\frac1{6d}\right|\le\frac2{d^2},
 \qquad \left|\phi'(d)+\frac1{6d^2}\right|\le\frac8{d^3}.
\end{equation}
\end{lemma}
\begin{proof}
From Lemma~\ref{lem:mean}, $\log x\le x-1$ gives $\phi(d)\le 2d\,\Ex((Y+1)/d-1)=2$. The
lower bound is zero. Comparing derivatives at $u\ge0$ and values at zero gives
\[
 \frac{u^3}{6(1+u)^2}\le T(u)\le\frac{u^3}{6(1+u)}.
\]
Thus $R_k=(k+1)(k+2)(k+3)(k+4)T_k-(k+4)/6$ satisfies
$0\le R_k\le(k+4)/(3(k+1))\le4/3$.
With $p_j=\Prb(Y=j)$, multiply~\eqref{eq:slope} by $d^2e^{-d}$ and shift indices to get
\[
 d^4\left(g'(d)+\frac1{6d^3}\right)=
 \frac{p_1}{6}+\frac{4p_2}{3}-\frac{5p_3}{2}
   -\sum_{k\ge0}R_kp_{k+4}.
\]
The coefficients of these probabilities have absolute value at most three. Integrate
the derivative bound from $d$ to infinity using the limit of $g$. This gives
$|g(d)-1/(12d^2)|\le1/d^3$. Substitution in $\phi=1+2dg$ and $\phi'=2g+2dg'$
proves~\eqref{eq:phi}.
\end{proof}

For later use, the global Taylor bounds are
\begin{equation}\label{eq:taylor}
 0\le D_d(y)\le 2(y-d)^2/d,\qquad
 |D_d(y)-(y-d)^2/d|\le 2|y-d|^3/d^2 \qquad (y\ge0).
\end{equation}
The first follows by convexity and $\log x\le x-1$. For $y\le d/2$ it gives
the second directly. Otherwise Taylor's theorem gives the second since
the third derivative in $y$ has magnitude $2/y^2$.

\begin{lemma}\label{lem:scales}
The functions $\sigma^2,s^2$ are continuous and positive on $(0,\infty)$,
and
\begin{equation}\label{eq:variance}
             \sigma^2(d)\to2,\quad s^2(d)\to2\qquad(d\to\infty).
\end{equation}
Put $f(y)=y\log y$, $f(0)=0$, and $\mu(d)=\Ex f(Y)$.
As $d\downarrow0$,
\begin{align}
 \mu(d)&=d^2\log2+O(d^3),\qquad \mu'(d)=2d\log2+O(d^2),\nonumber\\
 s^2(d)&\sim8(\log 2)^2d^2,\qquad \sigma^2(d)\sim4d(\log d)^2.\label{eq:scales}
\end{align}
\end{lemma}
\begin{proof}
Continuity follows from local uniform convergence of the moment series.
The projection identity following Lemma~\ref{lem:mean} gives positivity
since the second difference of $D_d$ at $0,1,2$ is $4\log 2$.
For $Y\sim\Pois(d)$, the fourth and sixth centered moments are
$3d^2+d$ and $15d^3+25d^2+d$. Hence the quadratic term in
\eqref{eq:taylor} has variance tending to two and the error tends to
zero in mean square as $d\to\infty$. Use Lemma~\ref{lem:bias} for the
projection term.

At zero the series for $\mu$ and $\Ex f(Y)^2$ start at $Y=2$, with
leading coefficients $\log 2$ and $2(\log2)^2$ respectively.
Differentiation gives the expansion for $\mu'$ and
$\Cov(f(Y),Y)=d\mu'(d)$. Since $\phi(d)=2(\mu(d)-d\log d)$,
\[
 D_d(Y)-\phi(d)-\phi'(d)(Y-d)=
         2\{f(Y)-\mu(d)-\mu'(d)(Y-d)\}.
\]
Thus $s^2(d)=4(\Var f(Y)-d\mu'(d)^2)$ and
$\sigma^2(d)=s^2(d)+d\phi'(d)^2$, giving \eqref{eq:scales}.
\end{proof}

\begin{lemma}\label{lem:mismatch}
For $9/20\le d\le1/2$,
\[
 \sigma^2(d)\le\Ex(D_d(Y)-1)^2\le4/9+d^4+4d^3+2d^2<2 .
\]
\end{lemma}
\begin{proof}
Use the Poisson weights of Lemma~\ref{lem:mean}. For $0<d\le1/2$ with
$\log(2/d)\le3/2$, and $y\ge2$, the inequality $\log(y/d)\le y/2+1/2$ gives
$D_d(y)-1\le y(y-1)$. The logarithmic hypothesis holds on the stated interval since
$\log(2/d)\le0.6932+0.799$. As $D_d(y)\ge0$, the same upper bound holds for the
absolute value when $y\ge2$. At $y=0,1$ the absolute value is at most $2/3$, using the
endpoint logarithms and monotonicity in $d$.

For falling factorials, $(y)_2^2=(y)_4+4(y)_3+2(y)_2$. Taking expectations gives the
bound since $\Ex(Y)_k=d^k$. It ensures convergence of the second moments. Centering at
the mean minimizes squared error, and substituting $d=1/2$ gives the upper bound
$4/9+17/16<2$.
\end{proof}

\begin{theorem}\label{thm:poissonlimits}
Let $Y_j$ be independent $\Pois(d)$ variables in a row of length $n$,
where $d>0$ can depend on $n$. If $nd\to\infty$ the sum of
$D_d(Y_j)-\phi(d)$ divided by $\sqrt n\,\sigma(d)$ converges in law to
a standard normal. If $d$ is bounded and $nd^2\to\infty$ the sum of
$D_d(Y_j)-\phi(d)-\phi'(d)(Y_j-d)$ divided by $\sqrt n\,s(d)$ does too.
\end{theorem}
\begin{proof}
Use Lyapunov's condition with third absolute moments. For $d$ bounded
below, \eqref{eq:taylor} and the sixth Poisson moment bound the third
absolute moment of $D_d(Y)$. Centering by the mean in Lemma~\ref{lem:mean}
costs a bounded term by Lemma~\ref{lem:bias}. Its variance stays positive
uniformly by Lemma~\ref{lem:scales}. For the projected statistic on any
compact subinterval of $(0,\infty)$ use the continuous moment series
and positivity.

As $d\to0$ the series for $\Ex|f(Y)|^3$ starts at order $d^2$, and
$\Ex|Y-d|^3\le2d+3d^2$ by the second and fourth moments. Thus the third
absolute moments of the centered and projected summands are respectively
$O(d|\log d|^3)$ and $O(d^2)$. By Lemma~\ref{lem:scales} the Lyapunov
ratios are $O((nd)^{-1/2})$ and $O((nd^2)^{-1/2})$. Apply these arguments
along subsequences to cover arbitrary rows.
\end{proof}

\subsection{Comparison with the reference distribution}
\begin{theorem}\label{thm:transfer}
Let $a\ge0$ and $\Prb(|Y-X|>a)\le\epsilon$. If $X$ has distribution
function within $\eta$ uniformly of a $1$-Lipschitz distribution function $F$, then
$|\Prb(Y\le t)-F(t)|\le a+\epsilon+\eta$.
\end{theorem}
\begin{proof}
Off the exceptional event sandwich $\{Y\le t\}$ between $\{X\le t-a\}$ and $\{X\le
t+a\}$. Apply the bounds to both endpoints.
\end{proof}

In particular, a remainder tending to
zero in probability does not affect a uniform approximation by a normal law of unit
variance.

\begin{theorem}\label{thm:distance}
Let $F,G$ be within $\epsilon,\eta$ uniformly of $\Phi(\cdot-a),\Phi$ respectively, with $a\ge0$. Then
\[
 2\Phi(a/2)-1-\epsilon-\eta\le |F(a/2)-G(a/2)|
 \le\|F-G\|_\infty\le2\Phi(a/2)-1+\epsilon+\eta .
\]
Along sequences with $\epsilon,\eta\to0$, the norm tends to zero if and only if $a\to0$.
\end{theorem}
\begin{proof}
The derivative of $\Phi(x)-\Phi(x-a)$ is nonnegative until $a/2$ and nonpositive
thereafter, by comparing the squares $x^2$ and $(x-a)^2$. Symmetry gives the maximum.
Use both triangle inequalities, continuity and strict increase of $\Phi$.
\end{proof}

\begin{corollary}\label{cor:large}
For $d\ge\log^{10} n$,
\[
     L-n\phi(d)=Q-n+\op(\sqrt n),\qquad
     (L-n\phi(d))/\sqrt n\Rightarrow\mathcal N(0,2).
\]
\end{corollary}
\begin{proof}
The first assertion follows from Lemmas~\ref{lem:expansion}
and~\ref{lem:centering} by Chebyshev's inequality. For the second apply
Lemma~\ref{lem:score} and the continuity theorem for characteristic
functions. The central limit theorem for Gaussian squares gives
$(Q-n)/\sqrt n\Rightarrow\mathcal N(0,2)$, so the first assertion
gives the same limit for the centered likelihood.
\end{proof}

For $\liminf d>0$ we claim
\begin{equation}\label{eq:reference}
 Z_d\Rightarrow\mathcal N(0,1),\qquad
 \frac{\chi^2_{n-1}-(n-1)}{\sqrt{2(n-1)}}\Rightarrow\mathcal N(0,1).
\end{equation}
The second assertion is the central limit theorem for Gaussian squares.
Below the cutoff $\log^{10} n$ the first follows from \eqref{eq:independent}
and Theorem~\ref{thm:poissonlimits}, since $\sigma(d)$ stays bounded away
from zero and the total deviance is tight. Above the cutoff, apply Corollary~\ref{cor:large} and
\eqref{eq:variance}.
These bounds apply on the corresponding subsequences, and convergence to a continuous
distribution function is uniform by monotonicity and compact approximation.
Theorem~\ref{thm:transfer} therefore applies also after adding a vanishing error.

For
$d\to\infty$, use the same centering and scaling on $L$. Its distribution function is
within $o(1)$ uniformly of $\Phi(\cdot-a_n)$ where
\begin{equation}\label{eq:shift}
 a_n=\frac{n\phi(d)-(n-1)}{\sqrt{2(n-1)}}
   =\frac{\sqrt n}{6\sqrt2\,d}(1+O(1/d))+O(n^{-1/2}).
\end{equation}
Indeed the ratio of the standard deviations tends to one and a common translation
preserves uniform distance. The shift is eventually positive.
Theorem~\ref{thm:distance} proves the claimed equivalence when $d\to\infty$.

If $d/\sqrt n$ fails to diverge, choose a subsequence with bounded ratio and on which
$d$ has an extended limit. A divergent $d$ was just treated. For $d\to0$, $L/n\to0$ in
probability while $\chi^2_{n-1}/n$ concentrates at one. If $d\to d_0\in(0,\infty)$,
pass to a further subsequence on which $\sqrt n(\phi(d)-1)$ has an extended limit. An
infinite displacement precludes convergence to the reference law. A finite one requires
$\phi(d_0)=1$ and then Lemmas~\ref{lem:unique} and~\ref{lem:mismatch} give limiting
variance $\sigma^2(d_0)/2<1$ in chi-square units. No translation of that normal law can
give the reference limit. This proves the main theorem.

\section{Proof of Theorem~\ref{ext:critical}. The error at the threshold}\label{sec:critical}
Theorem~\ref{ext:critical} requires the size of the displacement on the reference
scale. Since $\bar d\asymp d$, the hypothesis implies $d=O(\sqrt n)$, so $\bar
d-d=O(1)$ and $d/\sqrt n\to a$. Equation~\eqref{eq:shift} gives $a_n\to1/(6\sqrt2\,a)$.
The uniform normal comparison proves the asserted weak limit. Substitution in
Theorem~\ref{thm:distance} gives the distance, since a common increasing affine map
leaves Kolmogorov distance unchanged.

\section{Proof of Theorem~\ref{ext:normal}. Normal calibrations}
We first determine the approximation error when $d\to0$.
On this scale the full design gains a constant from the exclusion of multiple
arcs. That constant is negligible for the normal limits and decisive at their
lower boundaries.

\subsection{The effect of excluding loops and multiple arcs}
\begin{lemma}\label{lem:correction}
For $x\ge0$,
\[
 x-x^2/2\le\log(1+x)\le x-x^2/2+x^3/3 .
\]
If $0\le w_{ij}\le\delta\le1/2$ and $0\le a\le1$, then
\begin{align*}
 \Big|\gap(w,a)-\sum_i w_{ii}
  -\tfrac12\sum_{i\ne j}w_{ij}^2
  -(1-a)\sum_{i<j}w_{ij}w_{ji}\Big|
 \le12\delta\sum_{i\ne j}w_{ij}^2.
\end{align*}
\end{lemma}
\begin{proof}
The derivatives of the two nonnegative differences in the logarithm bounds are
$x^2/(1+x)$ and $x^3/(1+x)$. For an unordered pair let $t=w_{ij}+w_{ji}$ and $v=a
w_{ij}w_{ji}$. Then $v\le t^2$, $t\le1$ and $t+v\le2t$. The error in replacing
$t-\log(1+t+v)$ by $t^2/2-v$ lies between $-(t+v)^3/3$ and $tv+v^2/2$. Its absolute
value is at most $3t^3\le12\delta(w_{ij}^2+w_{ji}^2)$. Sum over pairs.
\end{proof}

\begin{lemma}\label{lem:isolate}
Let $I=\sum_i(u_i+v_i)(u_i+v_i-1)$ for the observed margins.
For every $\varepsilon>0$ there is an $\eta>0$ such that
$1\le\eta N$, $N\le\eta n$, $M=0$ and $I\le\eta N$ imply
\[
 \left|L-\left(\sum_jD_d(v_j)-D_{nd}(N)\right)-1\right|\le\varepsilon
 \qquad(d>0).
\]
\end{lemma}
\begin{proof}
Take $\eta=\min(1/1000,\varepsilon/512)$. Expanding $I$ bounds
$\sum u_i(u_i-1)$, $\sum v_i(v_i-1)$ and $\sum u_iv_i$ by $\eta N$.
Since $r^2\le2r(r-1)+1$, each squared margin is at most $3\eta N$.
In the sender model replace the column margins by $N/n$, which preserves
the upper bounds on the squares and the overlap.
In either model let $\gamma=\sqrt{3\eta N}/N\le3\eta$,
$z_{ij}=u_iv_j/N$ and $Q=\sum_{ij}z_{ij}^2$.
Then $z_{ij}\le3\eta$ and $\sum_i z_{ii}\le\eta$.
Lemma~\ref{lem:margin} gives $1\le Q\le1+3\eta$ in $\F$ and
$Q\le2\eta$ in $\A$.

Write $P$ for the corresponding Poisson maximum.
Apply Lemma~\ref{lem:loopless} and Theorem~\ref{thm:likelihood} with $B=0$.
For $x=z_{ij}+z_{ji}$ one has $U+V\le(1+12\eta)x\le12\eta$.
Thus the penalty on this pair is at most
\[
 16\gamma^2x+(1/2+66\eta)x^2.
\]
Indeed $(1+12\eta)^2\le1+36\eta$ and
$(U+V)^3\le48\eta x^2$. Summing over unordered pairs uses
$\sum x\le N$ and $\sum x^2\le Q+(\sum_i z_{ii})^2$.
Since $\gamma^2 N=3\eta$, the log likelihood is at most
$P+Q/2+182\eta$.

For lower bounds use the product factors and $a=1$, taking limits at
zero factors. This gives at least $P$ in $\A$. In $\F$ the
off-diagonal square sum lies between $1-\eta$ and $2$, so
Lemma~\ref{lem:correction} gives at least $P+1/2-73\eta$.
Twice the difference of the suprema therefore differs from twice the
difference of the Poisson maxima plus one by at most $512\eta$.
Theorem~\ref{thm:fit} identifies the latter Poisson difference.
\end{proof}

When $d\to0$, Lemma~\ref{lem:couple} gives agreement of the whole Poisson
array and the graph with probability tending to one, since the discrepancy
is integer valued. For the independent Poisson cells let $Z_i$ count the entries in the
union of row $i$ and column $i$, counting $(i,i)$ once.
The Poisson mean of $Z_i$ is at most $nx_i+d\le(C+1)d$.
Thus $\Ex\sum_i Z_i(Z_i-1)\le(C+1)^2nd^2$. On successful coupling
this sum equals $I$, since the diagonal vanishes. Consequently
$I=0$ with probability tending to one if $nd^2\to0$, and
$I/N\to0$ in probability if $d\to0$ and $nd\to\infty$.
In the latter regime the Poisson total gives $N/(nd)\to1$ in
probability. The expected mutual count is $O(d^2)$.

Consequently for $d\to0$, $nd\to\infty$, Lemma~\ref{lem:isolate} and
Theorem~\ref{thm:fit} give
\begin{align}
 L&=1+2\left(\sum_j f(Y_j)-N\log(N/n)\right)+\op(1),\label{eq:one}\\
 L-n\phi(\widehat d)&=1+2\left(\sum_j f(Y_j)-n\mu(\widehat d)\right)+\op(1).
 \label{eq:two}
\end{align}
Here $N=\sum_j Y_j$ on agreement. Set $\mu(0)=0$.

\subsection{Sufficiency}
If $d\to0$ and $nd\to\infty$, then $L-n\phi(d)$ equals the sum of the
centered Poisson deviances plus $1-D_{nd}(N)+\op(1)$ by \eqref{eq:one}.
The latter term is tight, and $\sqrt n\,\sigma(d)\to\infty$ by
\eqref{eq:scales}. Theorem~\ref{thm:poissonlimits} gives the standard
normal limit. Together with \eqref{eq:reference} this proves sufficiency
for $Z_d$ by subsequences.

For the estimated mean suppose first that $d$ tends to a finite limit,
possibly zero, with $nd^2\to\infty$. Write $T=\sum_j Y_j$. By
Lemma~\ref{lem:couple}, $|N-T|=\Op(d)$ and $T-nd=\Op(\sqrt{nd})$.
Thus $\widehat d/d\to1$ in probability. The center and scale satisfy
\begin{equation}\label{eq:plugin}
 n\{\phi(\widehat d)-\phi(d)\}=\phi'(d)(T-nd)+\Op(1),\qquad
 s(\widehat d)/s(d)=1+\op(1).
\end{equation}
Interpret the scale as zero when $N=0$.
Indeed $d|\phi'(d)|$ is bounded on bounded intervals. With
$J(d)=\Ex\log(Y+1)$ we have $\mu(d)=dJ(d)$.
The derivatives $J'$ and $J''$ are expectations of the first and second
forward differences of $\log(Y+1)$, each bounded by one in absolute value.
Consequently $|\phi''(v)|=O(1/d)$ on $d/2\le v\le2d$.
The Taylor error after multiplication by $n$ is
$O(n(\widehat d-d)^2/d)=\Op(1)$. Lemma~\ref{lem:scales} gives the scale
assertion and $\sqrt n\,s(d)\to\infty$.

For a positive limiting $d$, combine \eqref{eq:plugin} with
\eqref{eq:independent}. For limit zero, use \eqref{eq:one} and the tight
total deviance. In each case the numerator of $\widehat Z$ equals
\[
 \sum_j\{D_d(Y_j)-\phi(d)-\phi'(d)(Y_j-d)\}
       +\op(\sqrt n\,s(d)).
\]
Apply Theorem~\ref{thm:poissonlimits}.

For $d\to\infty$ each dyad count $W$ satisfies $W^2\le2W$, so
$\Var N\le2\Ex N$. Hence $\widehat d/d$ is bounded above and away from
zero with probability tending to one and
\[
 \widehat d-d=\Op((d^2+d)/n+\sqrt{d/n}).
\]
By \eqref{eq:phi}, $\sqrt n\,|\phi(\widehat d)-\phi(d)|=\Op(n^{-1/2}+d^{-3/2})$
even if $\widehat d/d$ does not approach one. Both variances tend to two
in probability by \eqref{eq:variance}. Therefore $\widehat Z-Z_d=\op(1)$.
This proves sufficiency for $\widehat Z$.

\subsection{Necessity}
If $nd$ has a bounded subsequence, pass to $nd\to\tau<\infty$. By the
coupling $\Prb(N=0)\to e^{-\tau}>0$. On this event $L=0$ so each statistic
has an atom of nonvanishing size, incompatible with uniform convergence to a
continuous distribution function. This applies even if the location of
the atom varies.

Suppose $nd\to\infty$ but $nd^2\to\lambda<\infty$ along a subsequence.
By \eqref{eq:scales}, $\sqrt n\,s(\widehat d)\to\sqrt{8\lambda}\log2$
in probability. The first limit of Theorem~\ref{ext:collision}, proved
below directly from \eqref{eq:two}, gives a discrete limit for the
numerator with lower endpoint $1-2\lambda\log2$. If $\lambda>0$ the
standardized limit is discrete. If $\lambda=0$ the numerator tends to
one and $\widehat Z$ diverges to positive infinity in probability.
This proves necessity by subsequences.

\section{Proof of Theorem~\ref{ext:collision}. Discrete limits}\label{sec:collision}
\begin{lemma}\label{lem:collision}
For integers $0\le v_j\le2$ of positive total, with $m=\sum_jv_j/n$ and any $u\in\RR$,
\[
 \sum_j D_m(v_j)-2n(u-m\log m)=4\log(2)\,\#\{j:v_j=2\}-2nu .
\]
\end{lemma}
\begin{proof}
The linear terms cancel on summation, and only $v_j=2$ contributes to $\sum_j f(v_j)$.
\end{proof}

Suppose $nd\to\infty$ and $nd^2\to\lambda<\infty$. With probability tending to one
every $Y_j$ is at most two since $nd^3\to0$. The number of double arrivals is binomial
with parameters $n$ and $e^{-d}d^2/2$, so it converges to $J\sim\Pois(\lambda/2)$. Also
$n\mu(\widehat d)\to\lambda\log2$ in probability. Lemma~\ref{lem:collision} with
$u=\mu(\widehat d)$ and \eqref{eq:one} give the first limit.

Suppose instead $nd\to\tau<\infty$. Lemma~\ref{lem:couple} gives
$N\Rightarrow\Pois(\tau)$. The incident count estimate following
Lemma~\ref{lem:isolate} shows that with probability tending to one no two
arcs share an endpoint.

\begin{lemma}\label{lem:matching}
For each fixed $k\ge0$ and every $\varepsilon>0$, for all sufficiently
large $n$ every directed matching of $k$ arcs satisfies
$|L-n\phi(k/n)-c_k|\le\varepsilon$.
\end{lemma}
\begin{proof}
The empty graph has zero gain and $\phi(0)=0$.
Suppose $k\ge1$ and $n\ge2(k+1)$.
For $m>1$ put $b_m=-\log m+(m-1)\log(1-1/m)$ and set $b_1=0$.
The supremum of $\log z-m\log(1+z)$ for $z>0$ is $b_m$, attained at
$1/(m-1)$ if $m>1$ and approached as $z\to\infty$ if $m=1$.
In $\F$ retain only the active $k$ by $k$ rectangle in the normalizer
and omit the reverse arc on each retained dyad. Since each active margin
is one and $\log z_{ij}=\log r_i+\log t_j$, the sum of log odds on the
matching equals the sum on the rectangle divided by $k$. The resulting upper
bound is the sum of $\log z-k\log(1+z)$ over the rectangle divided by
$k$. Taking $a=1$ and letting inactive factors tend to zero realizes
this bound in the limit at a common optimal $z$. Thus
$\sup_{\F}\ell=k b_k$.

In $\A$ retain the $k$ active rows against the $n-k$ inactive senders
and omit reverse arcs. The resulting upper bound is $k b_{n-k}$.
Theorem~\ref{thm:likelihood} at the Poisson fit with $a=1$ gives
the lower bound $-k\log n-k$.
Using $\log x\le x-1$ on $n/(n-k)$ and $1-1/(n-k)$ yields
\[
 0\le \sup_{\A}\ell+k\log n+k\le \frac{2k(k+1)}n.
\]
For $Y\sim\Pois(k/n)$, Lemma~\ref{lem:mean} and
$0\le\Ex\log(Y+1)\le k/n$ give
$0\le n\phi(k/n)+2k\log(k/n)\le2k^2/n$.
Combining the bounds gives
$|L-n\phi(k/n)-c_k|\le(4k(k+1)+2k^2)/n$.
\end{proof}

The bound is uniform for $k$ in any fixed finite interval.
Tightness of $N$ therefore gives $L-n\phi(\widehat d)-c_N\to0$ in
probability and yields the claimed law.

\section{Discussion}\label{sec:discussion}

\subsection{Mathematical implications and limitations}
At the critical scale the chi-square test rejects too often under the null. For a fixed
nominal upper-tail probability $\alpha\in(0,1)$, its rejection probability tends to
$1-\Phi(\Phi^{-1}(1-\alpha)-1/(6\sqrt2\,a))$. The bias accumulates across receivers
even with identical senders.

The estimated center and scale give a normal calibration when $nd^2$ diverges. As $d$
tends to zero and $nd^2$ stays bounded, the centered statistic instead has discrete
subsequential limits. The scale $nd^2$ measures how often arcs reach the same receiver, whereas
$nd$ measures the total supply of arcs. Both interpretations rely on comparable sender odds
and bounded log reciprocity.

\subsection{Open questions and promising directions}
Can a few active senders change the threshold at a given expected mean
degree? The replacement error in a column involves $\sum_i x_i^2$, and
Lemma~\ref{lem:geometry} uses a lower bound on the odds of every sender.
An analysis that groups senders by odds might express the answer in terms of
the concentration of their activity.

What explicit error bound holds for the normal approximation near the
threshold, uniformly in the sender odds satisfying \eqref{eq:class} for
fixed $c,C$? Such a bound would distinguish
the bias of the chi-square reference from the error of the fitted calibration
at finite $n$.

What replaces the critical law when reciprocity grows with $n$? Mutual
dyads can then contribute at the same order as single arcs. The proof of
Lemma~\ref{lem:fixed} pays for each such dyad separately. An estimate
matching their total in expectation might work when there are many.

\subsection{AI usage}
AI systems developed the arguments and computations, searched the literature, wrote the
manuscript and Lean proofs, and conducted independent checks of the likelihood
comparisons, probability estimates and formal statements. No human verification or
understanding of the proofs is claimed.

\subsection{Lean formalization}
The Lean~4 project \cite{lean} proves the main theorem and
Theorems~\ref{ext:critical}, \ref{ext:normal} and~\ref{ext:collision}
for comparable odds and independent dyads of the given law.
The likelihood ratio is a difference of suprema. The proof uses the
projection comparison, the cubic moment estimate and the entropy bound
at near fits. The Poisson series gives both the unique crossing and the
estimates of the bias. The sparse estimates include the coupling,
redistribution at fixed mutual pairs and the constant-order correction.

The finite attainment argument, the integral interpretation of the sign
of the bias and the implication for rejection probabilities are manuscript
arguments. Finite checks on projections, margins and Poisson moments are
separate from the formal proofs.

\end{document}